\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{tikz,tikz-cd}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[width=159mm,top=24mm,bottom=24mm,headheight=14pt,headsep=9mm]{geometry}
\usepackage{microtype,xcolor,fancyhdr}
\definecolor{ink}{HTML}{16495A}
\usepackage[colorlinks=true,citecolor=ink,linkcolor=ink,urlcolor=ink,
  pdfauthor={Chi Zhang},
  pdftitle={A Topological Obstruction to Algebraic Approximation under Tilting},
  pdfsubject={Algebraic approximation, tilting and dominant projections}]{hyperref}
\newcommand{\an}{\mathrm{an}}
\newcommand{\ad}{\mathrm{ad}}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\PP}{\mathbf P}
\newcommand{\QQ}{\mathbf Q}
\newcommand{\FF}{\mathbf F}
\newcommand{\topo}{\mathrm{top}}
\newcommand{\cO}{\mathcal O}
\newcommand{\Z}{\mathbf Z}
\newcommand{\incl}{\lhook\joinrel\longrightarrow}
\DeclareMathOperator{\Fr}{Fr}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\NS}{NS}
\DeclareMathOperator{\Alb}{Alb}
\newcommand{\stag}[1]{\texttt{#1}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newtheorem*{approxconj}{Conjecture (Scholze, \cite[Conj.~2.15]{Survey})}
\begin{document}
\thispagestyle{plain}
\begin{center}
  \Large\bfseries A Topological Obstruction to Algebraic\\
  Approximation under Tilting\\[1pt]
  {\normalfont\normalsize Chi Zhang}
\end{center}
\vspace{-22pt}
\begingroup
\linespread{0.97}\selectfont
\setlength{\abovedisplayskip}{6pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 1pt minus 2pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt minus 1pt}
\section{Introduction}
\subsection{Scholze's approximation conjecture}

Can one prove the weight--monodromy conjecture over $p$-adic fields by
reducing it to the case of local fields of characteristic $p$?
Scholze identifies this question as the original motivation for the
theory of perfectoid spaces \cite[p.~193]{Survey}. In his 2012 paper
\emph{Perfectoid spaces}, he credits Michael Rapoport with the suggestion
that a sufficiently ramified extension of the ground field might make
such a reduction possible \cite[p.~311]{Sch}.

The relation between weights and local monodromy already appears in
Deligne's 1970 ICM address in Nice \cite[\S8]{Hodge}. Let $X$ be a smooth
proper variety over a nonarchimedean local field $k$ of residue
characteristic $p$, and let $\ell\ne p$ be a prime. Write $M_\bullet$ for
the monodromy filtration, centered at zero, on
$H^i_{\et}(X_{\bar k},\QQ_\ell)$. The conjecture predicts that geometric
Frobenius acts on the $j$-th graded piece with weight $i+j$. In equal
characteristic, Deligne's theorem on local monodromy for pure sheaves on
curves over finite fields \cite[Th.~1.8.4]{Weil} gives the result for
families over such curves. Terasoma \cite[Lem.~1.2]{Ter} and Tetsushi Ito
\cite[Prop.~7.1]{Ito} treated the general equal-characteristic case by specialization.

Suppose now that $k$ is a finite extension of $\QQ_p$ with residue field
$\FF_q$. Choose a uniformizer $\varpi$ and a compatible system of its
$p$-power roots. The perfectoid field $K$ used by Scholze and its tilt
are given by
\[
 K=\Bigl(\bigcup_{r\geq 0} k(\varpi^{1/p^r})\Bigr)^{\!\wedge},
 \qquad
 K^\flat\simeq\Bigl(\bigcup_{r\geq 0}\FF_q((t^{1/p^r}))\Bigr)^{\!\wedge}.
\]
Restriction to $G_K$ retains both the Frobenius weights and the monodromy
operator \cite[p.~309]{Sch}. By the field-of-norms theory of Fontaine and
Wintenberger \cite{FW}, we may identify $G_K$ with $G_{K^\flat}$.
How can we use this identification to reduce the weight--monodromy
conjecture in characteristic zero to the known case of characteristic $p$?

Scholze's approach to this problem begins with the ambient space.
For projective space, consider the tower obtained by iterating
$\varphi([x_0:\cdots:x_n])=[x_0^p:\cdots:x_n^p]$. Tilting the perfectoid
space at infinite level gives a homeomorphism
\[
 \big|(\PP^n_{K^\flat})^{\ad}\big|
 \ \simeq\ \varprojlim_{\varphi}\big|(\PP^n_K)^{\ad}\big|.
\]
Projection to level zero defines a continuous map
$\pi\colon |(\PP^n_{K^\flat})^{\ad}|\to |(\PP^n_K)^{\ad}|$
and a compatible morphism of \'etale topoi \cite[Th.~8.5]{Sch}.
On $K^\flat$-rational points, $\pi$ applies the multiplicative map
$x\mapsto x^\sharp$ to each homogeneous coordinate. Since this map is
not additive, even the inverse image of a hyperplane can be complicated.

Take the line $L\subset\PP^2_K$ defined by $x_0+x_1+x_2=0$.
As Scholze explains \cite[pp.~200--201]{Survey}, $\pi^{-1}(|L^{\ad}|)$
is the topological inverse limit of the adic spaces of the Fermat curves
\[
 x_0^{p^r}+x_1^{p^r}+x_2^{p^r}=0,\qquad r\geq 0.
\]
Their genera grow without bound. The inverse image $\pi^{-1}(|L^{\ad}|)$
is what Scholze calls a ``fractal.'' It cannot be the analytification of
an algebraic subvariety. Indeed, it meets the line $x_2=0$ in infinitely
many geometric points without containing the line.

Scholze approached this problem by approximation. Given a hypersurface
$X\subset\PP^n_K$ and an open neighborhood $U$ of $|X^{\ad}|$, he
approximated its equation to obtain a hypersurface in $\pi^{-1}(U)$.
If $X$ has codimension $c$ and is cut out set-theoretically by $c$
equations, approximating each in turn gives an intersection in
$\pi^{-1}(U)$ of dimension at least $n-c=\dim X$. Further hyperplane
sections give equality \cite[Prop.~8.7 and Cor.~8.8]{Sch}.

Why does the dimension matter? Let $X$ be smooth and geometrically
connected of dimension $d$. By a theorem of Huber \cite[Th.~3.6(a)]{Hub},
Scholze could choose $U$ with the same geometric $\ell$-adic cohomology
as $X$. After a finite extension, pullback along $\pi$ and then to a smooth
projective alteration of a $d$-dimensional component of the approximation
gives a Galois-equivariant map preserving cup products. The $d$-th power of the hyperplane
class has nonzero image in top degree, so Poincar\'e duality exhibits
the cohomology of $X$ as a direct summand. In this way Scholze proved
weight--monodromy for smooth geometrically connected set-theoretic
complete intersections in smooth projective toric varieties
\cite[Th.~9.6 and Lem.~9.9]{Sch}. In his account of Scholze's work for the 2014
Clay Research Award, Rapoport described Scholze's theorem for set-theoretic complete intersections in
projective space as ``the first significant advance in over 30 years''
on weight--monodromy \cite[p.~12]{Rap}.

In \S2.2 of his survey \cite[p.~201]{Survey}, Scholze asked whether his proof
could be extended beyond set-theoretic complete intersections. He called
this ``the most urgent question'' and formulated the remaining step as
the following approximation conjecture.

\begin{approxconj}
Let $K$ and $K^\flat$ be as above, and let $X\subset\PP^n_K$ be a smooth
closed subscheme. For every sufficiently small open
neighborhood $U$ of $|X^{\ad}|$ in $|(\PP^n_K)^{\ad}|$, there exists a
closed subscheme $Z\subset\PP^n_{K^\flat}$ such that
\[
 |Z^{\ad}|\subseteq\pi^{-1}(U)
 \qquad\text{and}\qquad
 \dim Z=\dim X.
\]
\end{approxconj}

As Scholze pointed out \cite[p.~201]{Survey}, if this approximation
conjecture holds, the same argument proves the weight--monodromy
conjecture over $p$-adic fields. He also noted that the approximation
works locally since a smooth $X$ is locally a complete intersection.
Globally, extra equations may spoil the dimension estimate.

In his 2014 ICM article,
Scholze reported that he knew of no smooth geometrically connected
projective variety for which one could rule out every embedding as a
set-theoretic complete intersection in a smooth projective toric variety
\cite[p.~469]{ICM}.

In a 2021 answer on MathOverflow \cite{MO}, Scholze suggested viewing
the search for $Z$ as a tropical realization problem. He emphasized that
the tropical data one seeks to realize in characteristic $p$ already
admit an algebraic realization in characteristic zero.

Wear extended the weight--monodromy argument to smooth geometrically
connected set-theoretic complete intersections in abelian varieties
\cite[Th.~1.1.2]{Wear}. He discusses the difficulty of comparing this
class with the toric case in \cite[Rem.~6.2.6]{Wear}.

We study the global algebraic approximation problem posed in Conjecture~2.15.

\subsection{Main theorem}

\begin{theorem}\label{thm:main}
For every prime $p$ there exist a finite extension $k/\QQ_p$ and a smooth
geometrically integral projective variety $X/k$ of dimension $d\geq 3$
with the following property. Let $K$ be as in \S1.1. For every closed
immersion $X\hookrightarrow\PP^N_k$ there is an open neighborhood $U$
of $|X_K^{\ad}|$ in $|(\PP^N_K)^{\ad}|$ such that no closed subscheme
$Z\subseteq\PP^N_{K^\flat}$ satisfies
\[
 |Z^{\ad}|\subseteq\pi^{-1}(U)
 \qquad\text{and}\qquad
 \dim Z=d.
\]
The same assertion holds with $K$ replaced by $C=\mathbf C_p$,
$K^\flat$ by $C^\flat$, and $U$ by its base change $U_C$.
\end{theorem}

\medskip
\noindent\textbf{Idea of the proof.}
By the comparison theorem recalled by Scholze \cite[Th.~2.24]{Sch},
we may work directly with Berkovich analytifications throughout the
topological argument.

Let $D/k$ be a smooth projective curve of genus two with a split semistable
model whose skeleton $\Gamma$ has two vertices joined by three edges,
hence two independent cycles. The deformation retraction onto
$\Gamma$~\cite{BPR} gives
$\pi_1^{\mathrm{top}}(D_C^{\an})\cong\pi_1(\Gamma)\cong F_2$,
the free group of rank two.

Fix a nonconstant morphism $h:D\to\PP^1_k$. Let $L\subseteq\mathbf A_k^n$
be a linear $d$-plane on which no coordinate is constant, and let
$\overline L$ be its closure in $P=(\PP^1_k)^n$. Set
\[
 T:=D^n\times_P\overline L.
\]
After a finite extension of $k$, let $X$ be a projective resolution of a
geometrically irreducible component of $T_{\mathrm{red}}$ dominating $\overline L$.
We prove that, for a suitable choice of $L$, the resulting $X$ has the
property stated in Theorem~\ref{thm:main}.

Each coordinate morphism $g_i:X\to D$ gives a continuous map to the
skeleton,
\[
 X_C^{\an}\xrightarrow{\ g_{i,C}^{\an}\ }D_C^{\an}
 \xrightarrow{\ \text{retraction}\ }\Gamma
 \ \ =\ \
 \vcenter{\hbox{\begin{tikzpicture}[x=1cm,y=1cm,line width=.62pt]
    \draw (0,0) .. controls (0,.46) and (1.16,.46) .. (1.16,0)
          .. controls (1.16,-.46) and (0,-.46) .. (0,0);
    \draw (0,0)--(1.16,0);
    \fill (0,0) circle (1.55pt) (1.16,0) circle (1.55pt);
 \end{tikzpicture}}}.
\]
We take coefficients in $\QQ_\ell$ with $\ell\ne p$. Pulling back
$H^1(\Gamma)$ and passing to \'etale cohomology gives a two-dimensional
subspace $W_i\subseteq H^1_{\et}(X_C)$.

Fix a projective embedding of $X$. The maps to $\Gamma$ extend to a
common neighborhood of $X_C^{\an}$. Choose a tube $U$ small enough for
Ito's cohomological comparison \cite[Th.~4.9 and Cor.~4.11]{KIto}.
Suppose a $d$-dimensional approximation exists over $C^\flat$. Take a smooth
integral projective alteration $Y$ of a $d$-dimensional component
\cite[Th.~4.1]{dJ}.

Pulling back the extensions along the tilting projection and then to $Y$ gives
continuous maps $Y^{\an}\to\Gamma$. The key point is that the subspaces
they define are precisely the images of the $W_i$ under Scholze's
injection of graded rings
$\Psi:H^*_{\et}(X_C)\hookrightarrow H^*_{\et}(Y)$.

Each map to $\Gamma$ thus has rank two on $H^1$. We use this to obtain
a surjective morphism $f_i:Y\to D_i$ to a smooth projective integral
curve over $C^\flat$ such that
\[
 \Psi(W_i)\subseteq f_i^*H^1_{\et}(D_i).
\]

We now compare the two families of morphisms to curves. For every
$I\subseteq\{1,\ldots,n\}$ with $|I|=d$, we deduce from the cup-product
relations and the injectivity of $\Psi$ that
\[
 (g_{i,C})_{i\in I}:X_C\longrightarrow D_C^I\ \text{is dominant}
 \quad\Longleftrightarrow\quad
 (f_i)_{i\in I}:Y\longrightarrow\prod_{i\in I}D_i\ \text{is dominant}.
\]

Choose a finite morphism $h_i:D_i\to\PP^1_{C^\flat}$ for each $i$.
Consider the two composites
\[
\begin{array}{c@{\;}c@{\;}c@{\;}c@{\;}l}
 X_C &\xrightarrow{\ (g_{i,C})_{i=1}^n\ } & D_C^n
     &\xrightarrow{\ h_C^{\times n}\ } & (\PP^1_C)^n,\\[6pt]
 Y &\xrightarrow{\ (f_i)_{i=1}^n\ } & \displaystyle\prod_{i=1}^n D_i
     &\xrightarrow{\ \prod_i h_i\ } & (\PP^1_{C^\flat})^n.
\end{array}
\]
By construction the first has image $\overline L_C$. Let $W$ be the
reduced image of the second. Since $h$ and the $h_i$ are finite, composing
with them preserves the dimension of the image in any set of factors.
Thus for every $I$ of size $d$ we have
\[
 \operatorname{pr}_I:\overline L_C\longrightarrow(\PP^1_C)^I\ \text{is dominant}
 \quad\Longleftrightarrow\quad
 \operatorname{pr}_I:W\longrightarrow(\PP^1_{C^\flat})^I\ \text{is dominant}.
\]
In particular, $\dim W=d$, since $\overline L_C$ projects dominantly onto
some $d$ factors and $\dim W\leq\dim Y=d$.

In the main text we use a theorem of Cartwright and Varghese
\cite[Prop.~12]{CV} to construct, after a finite extension of $k$, a linear
$d$-plane $L$ for which no integral $d$-fold in $(\PP^1_{C^\flat})^n$
satisfies this equivalence for every $I$ of size $d$. This contradicts
the existence of $W$.

\medskip
\noindent\textbf{Organization of the paper.}
\begin{itemize}
  \setlength{\itemsep}{1pt}
  \setlength{\parsep}{0pt}
  \item[\textbf{\S2.}] We construct the genus-two curve $D$ and then,
    for a given $d$-plane $L$, the variety $X$.
  \item[\textbf{\S3.}] Given a $d$-dimensional approximation, we use tilting
    to obtain maps $Y^{\an}\to\Gamma$ of rank two on $H^1$ and show that
    the cup-product relations are preserved.
  \item[\textbf{\S4.}] We prove a Frobenius vanishing theorem for surfaces.
    In \S5 we use it to show that certain morphisms from $Y$ to abelian
    varieties have one-dimensional image.
  \item[\textbf{\S5.}] We construct surjective morphisms $f_i:Y\to D_i$ and
    use cup products to prove that, for every $I$ of size $d$,
    $(f_i)_{i\in I}$ is dominant if and only if $(g_{i,C})_{i\in I}$ is dominant.
  \item[\textbf{\S6.}] We apply a theorem of Cartwright and Varghese to
    choose $L$ so that the variety $X$ constructed in \S2 gives the
    counterexample in Theorem~\ref{thm:main}.
\end{itemize}
\endgroup

\clearpage
\fancyhead[R]{\small\textsc{The curve and the variety}}
\section{Construction of the curve and the variety}\label{sec:construction}

Fix a prime $p$ and put $C=\mathbf C_p$. We first construct a curve $D$
with two features. A finite map $h:D\to\PP^1$ will let us lift a linear
space to a product of curves. A retraction of $D_C^{\an}$ onto a graph
with two independent cycles will give us two independent cohomology classes
for each coordinate.

\subsection{A curve with a prescribed skeleton}\label{subsec:curve}

The graph we want has two vertices joined by three edges. To realize it
as a skeleton, we start with two copies of $\PP^1$ meeting at three
points. The graphs of $y=x$ and $y=x^2$ in $\PP^1\times\PP^1$ give just
such a pair, even in characteristic two.

Use homogeneous coordinates $[X_0:X_1]$ and $[Y_0:Y_1]$ on the two
factors over $\mathbf Z_p$. Put
\[
 \begin{aligned}
 A&=X_0Y_1-X_1Y_0,\qquad B=X_0^2Y_1-X_1^2Y_0,\\
 G&=X_0^2(X_0-X_1)Y_0^2+X_1^3Y_1^2.
 \end{aligned}
\]
Let $\mathcal D$ be the divisor of bidegree $(3,2)$ defined by
\begin{equation}\label{eq:curve}
                         AB+pG=0.
\end{equation}
Write $D$ for its generic fiber and $h$ for the first projection on $D$.

\begin{proposition}\label{prop:genus}
The curve $D/\QQ_p$ is smooth, projective and geometrically integral
of genus two, and $h$ is finite of degree two. The model $\mathcal D$
is split semistable with dual graph $\Gamma$ as above.
\end{proposition}

\begin{proof}
The reduction of $AB+pG$ is a nonzero divisor on the special fiber
of the ambient scheme, so $\mathcal D$ is flat over $\mathbf Z_p$.
Its special fiber is the union of the two graphs. On the diagonal
$A=0$, the restriction of $B$ is $X_0X_1(X_0-X_1)$. Its three simple
zeros give transverse intersections at $0,1,\infty$.

At each node $G$ is a unit. In compatible local trivializations, $u=A$
and $v=B/G$ are \'etale coordinates over $\mathbf Z_p$ by transversality.
Equation~\eqref{eq:curve} becomes $uv=-p$. Thus the three nodes are
split and each is smoothed on the generic fiber. Elsewhere on the special
fiber the model is smooth over $\mathbf Z_p$. These neighborhoods cover
$\mathcal D$ by properness, since the image of their closed complement
would be closed and disjoint from the closed point of $\operatorname{Spec}\mathbf Z_p$.

Over $\overline{\QQ}_p$ the divisor sequence
\[
 0\longrightarrow\mathcal O(-3,-2)\longrightarrow\mathcal O
 \longrightarrow\mathcal O_D\longrightarrow 0
\]
and the K\"unneth formula give $h^0(\mathcal O_D)=1$ and
$h^1(\mathcal O_D)=2$. Smoothness now gives geometric integrality.
A fiber of the first projection has intersection number two with $D$,
so $h$ is nonconstant, hence finite of degree two.
\end{proof}

Over $C$ the two components give the vertices of the skeleton and the
three nodes give its edges \cite[\S\S1.2, 4.9]{BPR}. The deformation
retraction $r:D_C^{\an}\to\Gamma$ therefore gives
\begin{equation}\label{eq:theta}
 \pi_1^{\topo}(D_C^{\an})\xrightarrow[\sim]{\,r_*\,}
 \pi_1(\Gamma)\simeq F_2,\qquad
 b_1(\Gamma)=3-2+1=2.
\end{equation}
Indeed, contracting any one of the three edges gives a wedge of two circles.

\subsection{Lifting a linear space}\label{subsec:lift}

Let $k\subset C$ be a finite extension of $\QQ_p$. We use $D$ and $h$
also for their base changes to $k$. Fix a linear $d$-plane
$L\subseteq\mathbf A_k^n$ on which no coordinate is constant. We leave
the choice of $L$ to \S6. Let $\overline L$ be its closure in
$P=(\PP^1_k)^n$ and form the fiber product
\begin{equation}\label{eq:fiber}
              T=D^n\times_{P}\overline L,
              \qquad D^n\xrightarrow{\ h^{\times n}\ }P .
\end{equation}
The map $T\to\overline L$ is finite and surjective by base change.
Choose an irreducible component of $T_{\bar k}$ dominating
$\overline L_{\bar k}$ and give it its reduced structure. Such a component
exists since $\overline L_{\bar k}$ is irreducible and the finitely many
component images are closed and cover it. The chosen component descends
to a finite extension of $k$. After replacing $k$ by this extension,
take a projective resolution $X$ of the descended variety \cite{Hir}. Thus $X$ is a smooth geometrically
integral projective $d$-fold. Write $a:X\to\overline L$ and
$g_i:X\to D$ for the induced maps. By construction $a$ is surjective
and generically finite.

\begin{lemma}\label{lem:projections}
Each $g_i$ is surjective. For every nonempty set of indices $I$, put
$g_I=(g_i)_{i\in I}$. Then
\[
  \dim g_I(X)=\dim\operatorname{pr}_I(\overline L)
             =\dim\operatorname{pr}_I(L).
\]
In particular, if $|I|=d$, the morphism $g_I:X\to D^I$ is dominant
if and only if the coordinate projection $L\to\mathbf A_k^I$ is surjective.
\end{lemma}

\begin{proof}
For each $I$ we have a commutative square
\[
\begin{tikzcd}[column sep=large,row sep=large]
 X \arrow[r,"g_I"] \arrow[d,"a"'] & D^I \arrow[d,"h^{\times I}"]\\
 \overline L \arrow[r,"\operatorname{pr}_I"'] & (\PP^1_k)^I .
\end{tikzcd}
\]
The left arrow is surjective and the right arrow is finite. Hence the top
and bottom images have the same dimension. The projection of $L$ is dense
in the bottom image and is a linear subspace of $\mathbf A_k^I$.
For $I=\{i\}$ it has dimension one, so the closed image $g_i(X)$
is all of $D$. For $|I|=d$ the two images have full dimension precisely
when the projected linear space is all of $\mathbf A_k^I$.
\end{proof}

\subsection{Two classes for each coordinate}\label{subsec:classes}

Fix a prime $\ell\ne p$. We use $\QQ_\ell$ coefficients for both singular
and \'etale cohomology. For a projective variety $S$ over $C$ or $C^\flat$,
write $\iota_S:H^1_{\topo}(S^{\an})\hookrightarrow H^1_{\et}(S)$ for
the natural comparison map, recalled in \S\ref{subsec:torsors}.
For each $i$ define
\[
 v_i:X_C^{\an}\xrightarrow{\ g_{i,C}^{\an}\ }D_C^{\an}
       \xrightarrow{\ r\ }\Gamma,\qquad
 W_i:=\iota_{X_C}\big(v_i^*H^1_{\topo}(\Gamma)\big).
\]
\begin{proposition}\label{prop:two}
The composite $\iota_{X_C}\circ v_i^*$ factors as
\begin{equation}\label{eq:two}
 H^1_{\topo}(\Gamma)
 \xrightarrow[\sim]{\,r^*\,} H^1_{\topo}(D_C^{\an})
 \xhookrightarrow{\ \iota_{D_C}\ } H^1_{\et}(D_C)
 \xhookrightarrow{\ g_{i,C}^*\ } H^1_{\et}(X_C).
\end{equation}
In particular $W_i$ is two-dimensional and lies in $g_{i,C}^*H^1_{\et}(D_C)$.
\end{proposition}

\begin{proof}
The factorization follows from functoriality. For the last injection,
take a closed point of the generic fiber of $g_{i,C}$ and normalize
its closure in $X_C$. This gives a smooth projective curve $B$ and a map
$c:B\to X_C$ such that $q=g_{i,C}\circ c:B\to D_C$ is finite surjective.
The trace formula gives
\[
 \operatorname{Tr}_q\circ c^*\circ g_{i,C}^*
   =\operatorname{Tr}_q\circ q^*
   =(\deg q)\,\mathrm{id}_{H^1_{\et}(D_C)}.
\]
The assertion follows from \eqref{eq:theta}.
\end{proof}

Why keep two independent classes for each coordinate? In
\S\ref{subsec:constraints} we will use their independence to rule out a
cyclic image on fundamental groups. For the dominance criterion in \S5,
one nonzero class from each $W_i$ will suffice.

\clearpage
\fancyhead[R]{\small\textsc{Tilting and approximation}}
\section{Tilting and the topology of an approximation}\label{sec:tilting}

Fix a closed immersion $X\hookrightarrow\PP^N_k$ and form $K$ as in
\S1.1, using the field $k$ obtained in \S\ref{subsec:lift}.
Write $\pi_C$ for the tilting projection of \S1.1 over $C$.
Its target is the ambient projective space, while the maps $v_i$ are
defined only on $X_C^{\an}$. To pull them back, we extend them to a
neighborhood and choose a tube inside it on which restriction to $X_C$
induces an isomorphism on \'etale cohomology.

\begin{theorem}\label{thm:transfer}
There is an open neighborhood $U$ of $|X_K^{\ad}|$ in
$\lvert(\PP^N_K)^{\ad}\rvert$ with the following property. Suppose that
$Z\subseteq\PP^N_{C^\flat}$ is a closed subscheme with
\begin{equation}\label{eq:approx}
  \dim Z=d,\qquad |Z^{\ad}|\subseteq\pi_C^{-1}(|U_C|).
\end{equation}
Let $Z_0$ be a $d$-dimensional irreducible component with its reduced
structure. Let $b:Y\to Z_0$ be an alteration with $Y$ smooth, integral
and projective.
There are continuous maps $u_i:Y^{\an}\to\Gamma$ and an injective
homomorphism of graded rings
\[
 \Psi:H^*_{\et}(X_C)\incl H^*_{\et}(Y)
\]
such that, for each $i$, the following diagram commutes.
\begin{equation}\label{eq:comparison}
\begin{tikzcd}[column sep=large,row sep=large]
 H^1_{\topo}(\Gamma) \arrow[r,"v_i^*"] \arrow[d,"u_i^*"'] &
 H^1_{\topo}(X_C^{\an}) \arrow[r,hook,"\iota_{X_C}"] &
 H^1_{\et}(X_C) \arrow[d,hook,"\Psi^1"]\\
 H^1_{\topo}(Y^{\an}) \arrow[rr,hook,"\iota_Y"'] && H^1_{\et}(Y).
\end{tikzcd}
\end{equation}
The neighborhood and the maps $u_i$ may be chosen independently of $\ell\ne p$.
\end{theorem}

Such an alteration exists by de Jong's theorem \cite[Th.~4.1]{dJ}.
We fix it once for all $i$. The point of \eqref{eq:comparison} is that
the classes transported by Scholze's injection still come from continuous
maps to the graph. We prove this by following a single finite torsor
around the diagram.

\subsection{The comparison in degree one}\label{subsec:torsors}

For a projective variety $S$ over $C$ or $C^\flat$ and a finite abelian
group $M$, there is a natural injection
\[
 \iota_{S,M}:H^1_{\topo}(S^{\an},M)\incl H^1_{\et}(S,M).
\]
Indeed, $S^{\an}$ is compact Hausdorff, locally contractible and has the
homotopy type of a finite simplicial complex
\cite[Ths.~14.2.4 and 14.4.1]{HL}. A class on the left is represented
by a topological $M$-torsor \cite[Tags \stag{03AI}, \stag{03AJ}]{Stacks}.
Glue disjoint copies of analytic opens
using its locally constant transition functions
\cite[Lem.~2.6]{dJ95}. The resulting finite \'etale torsor algebraizes
by proper GAGA \cite[\S3.4, Cor.~3.4.14]{Ber}. An algebraic section would give a
topological section, proving injectivity. This description also gives
functoriality and works for $M=\mathbf F_p$ in characteristic $p$.

For $M=\Lambda_m=\mathbf Z/\ell^m\mathbf Z$ take the inverse limit over
$m$ and invert $\ell$. Finite homotopy type identifies the source with
$H^1_{\topo}(S^{\an})$. Denote the resulting injection by $\iota_S$.
For varieties over a nonarchimedean local field, Berkovich identifies
the $\QQ_\ell$-cohomology of the geometric analytification with the
weight-zero part of geometric \'etale cohomology for $\ell\ne p$
\cite{Ber00}. The torsor argument above requires no local-field model of $Y$.

For $\Lambda_m$ we can describe the comparison in all degrees.
The maximal Hausdorff quotient $q_S:|S^{\ad}|\to S^{\an}$
\cite[Th.~2.24]{Sch} gives morphisms of topoi
\[
 (S^{\ad})_{\et}^{\sim}\longrightarrow
 \operatorname{Sh}(|S^{\ad}|)\xrightarrow{\ q_S\ }
 \operatorname{Sh}(S^{\an}).
\]
Pullback preserves cup products. On the right, sheaf cohomology agrees
with singular cohomology by local contractibility and paracompactness.
On the left we use algebraic--adic comparison \cite[Th.~9.7]{Sch}.
In degree one this recovers $\iota_{S,\Lambda_m}$, since the analytified
torsor is glued over the inverse images of the trivializing opens by the
same locally constant translations.

\subsection{One neighborhood for all the maps}\label{subsec:tube}

Embed $\Gamma$ in a Euclidean space as a retract of an open neighborhood.
The ambient Berkovich space $(\PP^N_C)^{\an}$ is compact Hausdorff, hence
normal, and $X_C^{\an}$ is closed in it. Tietze's extension theorem
applies to each real coordinate of $v_i$ on this closed subset.
Restricting the extended map to the inverse image of the retraction
domain and composing with the retraction gives an extension to an open
neighborhood of $X_C^{\an}$. Intersecting these finitely many neighborhoods
gives a single Berkovich open $O$ and maps
\[
 \widetilde v_i:O\longrightarrow\Gamma,\qquad
 \widetilde v_i|_{X_C^{\an}}=v_i .
\]

We need a neighborhood defined over $K$ that also computes the cohomology
of $X_C$. Here $q$ denotes the quotient map for $\PP^N_C$.

\begin{lemma}\label{lem:tube}
There is a quasi-compact adic open neighborhood $U$ of $X_K^{\ad}$ in
$(\PP^N_K)^{\ad}$ such that $q(|U_C|)\subseteq O$ and restriction along
$j:X_C^{\ad}\hookrightarrow U_C$ induces isomorphisms
\begin{equation}\label{eq:tube}
 j^*:H^s_{\et}(U_C,\Z/m\Z)\xrightarrow{\ \sim\ }
     H^s_{\et}(X_C^{\ad},\Z/m\Z)
 \qquad (s\geq0,\ p\nmid m).
\end{equation}
\end{lemma}

\begin{proof}
Take the schematic closure $\mathcal X\hookrightarrow\PP^N_{\cO_k}$.
This closed immersion is of finite presentation since $\cO_k$ is
Noetherian. On each standard affine chart choose generators
$F_1,\ldots,F_t$ of its ideal. On the corresponding bounded analytic
chart define the tube $U_r$ over $K$ by
\[
                  |F_j(x)|\leq|\varpi^r(x)|\qquad(1\leq j\leq t),
                  \qquad r\geq1.
\]
These weak inequalities define quasi-compact adic opens which agree on
overlaps and commute with base change to $C$
\cite[Prop.~4.1 and proof of Cor.~4.11]{KIto}.

Apply Ito's theorem \cite[Th.~4.9]{KIto} to the base change of the closed
immersion to $\cO_C$. Properness identifies the formal generic fibers
with the adic analytifications. Thus \eqref{eq:tube} holds for every
sufficiently large $r$, simultaneously for all $s$ and $m$ as stated.

On the Berkovich side the same inequalities cut out a compact subset
of each bounded chart. The finite unions of these subsets form a
decreasing sequence of compact sets with intersection $X_C^{\an}$.
They therefore lie in $O$ for all sufficiently large $r$.
Every point of the adic open $(U_r)_C$ has its maximal generization
in that open, so its image under $q$ lies in the corresponding compact
set. Taking $U=U_r$ for one such $r$ proves both assertions.
\end{proof}

\subsection{The maps on the alteration}\label{subsec:onY}

Fix $U$ as in Lemma~\ref{lem:tube} and suppose \eqref{eq:approx} holds.
The composite $q\circ\pi_C$ takes values in a Hausdorff space, so it
descends to a continuous map
\[
 \bar\pi_C:(\PP^N_{C^\flat})^{\an}\longrightarrow(\PP^N_C)^{\an}.
\]
By \eqref{eq:approx} and the choice of $U$, its restriction
$\rho$ to $Z_0^{\an}$ has image in $O$. We can now pull all the
extensions back to the same $Y$. The diagram defines the maps $u_i$.
\begin{equation}\label{eq:graphmaps}
\begin{tikzcd}[column sep=large,row sep=large]
 Y^{\an} \arrow[r,"b^{\an}"] \arrow[drr,bend right=9,"u_i"'] &
 Z_0^{\an} \arrow[r,"\rho"] & O \arrow[d,"\widetilde v_i"] &
 X_C^{\an} \arrow[l,hook',"\mathrm{incl.}"'] \arrow[dl,"v_i"]\\
 && \Gamma &
\end{tikzcd}
\end{equation}
In particular, $u_i=\widetilde v_i\circ\rho\circ b^{\an}$.
This construction only uses the ambient tilting projection. It requires
no map from $Y^{\an}$ to $X_C^{\an}$.

\subsection{Scholze's cohomological injection}\label{subsec:psi}

Write $g:Y\to\PP^N_{C^\flat}$ for the composite of $b$ with the inclusion
of $Z_0$. Let $V$ be the adic open $\pi_C^{-1}(|U_C|)$.
Then $g^{\ad}$ factors through a map $g_V:Y^{\ad}\to V$.
Scholze's tilting projection induces a morphism of \'etale topoi
$\pi_U:V_{\et}^{\sim}\to(U_C)_{\et}^{\sim}$
\cite[Th.~8.5(iii)--(v)]{Sch}. For $\Lambda_m=\Z/\ell^m\Z$, define
$\Psi_m$ by the composite
\begin{equation}\label{eq:psi}
\begin{tikzcd}[column sep=1.85em]
 H^*_{\et}(X_C^{\ad},\Lambda_m) \arrow[r,"{(j^*)^{-1}}"] &
 H^*_{\et}(U_C,\Lambda_m) \arrow[r,"\pi_U^*"] &
 H^*_{\et}(V,\Lambda_m) \arrow[r,"g_V^*"] &
 H^*_{\et}(Y^{\ad},\Lambda_m).
\end{tikzcd}
\end{equation}
The first arrow exists by \eqref{eq:tube}. All three arrows preserve cup
products and commute with reduction of coefficients. Applying algebraic--adic
comparison at the two ends \cite[Th.~9.7]{Sch}, taking the inverse limit in
$m$ and inverting $\ell$ gives the graded ring map $\Psi$.
Only the two proper endpoints enter this passage to $\QQ_\ell$.

We follow Scholze's proof of injectivity \cite[Lemmas~9.8--9.9]{Sch}.
Let $e:X_C\hookrightarrow\PP^N_C$ be the given embedding over $C$. Compatibility of $\pi_U$ with restriction to opens and the
identity $j^*\circ\operatorname{res}_{U_C}=e^*$ give a commutative square
\begin{equation}\label{eq:ambient}
\begin{tikzcd}[column sep=huge,row sep=large]
 H^{2d}_{\et}(\PP^N_C) \arrow[r,"\pi_C^*","\sim"'] \arrow[d,"e^*"'] &
 H^{2d}_{\et}(\PP^N_{C^\flat}) \arrow[d,"g^*"]\\
 H^{2d}_{\et}(X_C) \arrow[r,"\Psi^{2d}"'] & H^{2d}_{\et}(Y).
\end{tikzcd}
\end{equation}
The top arrow is an isomorphism by \cite[Prop.~8.6]{Sch}.
After choosing trivializations of the Tate twists on the two sides,
write $\eta_C$ and $\eta_{C^\flat}$ for the hyperplane classes.
Both top groups are one-dimensional, so
$\pi_C^*(\eta_C^d)=c\,\eta_{C^\flat}^d$ for some $c\in\QQ_\ell^\times$.
The dimension assumption now enters. Since $b$ is generically finite
over the $d$-fold $Z_0$, the projection formula gives
\[
 \deg\big(c_1(g^*\mathcal O(1))^d\cap[Y]\big)
       =(\deg b)\deg Z_0>0.
\]
Consequently $\Psi(e^*\eta_C^d)=c\,g^*\eta_{C^\flat}^d\ne0$.
Since $H^{2d}_{\et}(X_C)$ is one-dimensional, $\Psi$ is injective in
top degree. For every nonzero homogeneous class $\alpha$ on $X_C$,
Poincar\'e duality provides a complementary class $\beta$ such that
$\alpha\smile\beta\ne0$ in top degree. Then
$\Psi(\alpha)\smile\Psi(\beta)\ne0$, proving injectivity in every degree.

\subsection{Compatibility with the graph classes}\label{subsec:compatibility}

It remains to prove \eqref{eq:comparison}. Fix $i$ and a class
$\gamma\in H^1_{\topo}(\Gamma,\Lambda_m)$. Represent $\gamma$ by a
$\Lambda_m$-torsor on $\Gamma$, trivialized over an open cover
$(A_\lambda)$. Its transition functions are locally constant maps
$t_{\lambda\mu}:A_\lambda\cap A_\mu\to\Lambda_m$.

Put $w=\widetilde v_i\circ q|_{|U_C|}$. Gluing the trivial \'etale
torsors on the opens $w^{-1}(A_\lambda)$ by $t_{\lambda\mu}\circ w$
gives a class $\xi$ on $U_C$. On $|X_C^{\ad}|$ we have
$w\circ |j|=v_i\circ q_{X_C}$. Thus the description in
\S\ref{subsec:torsors} and the isomorphism \eqref{eq:tube} give
\[
 j^*\xi=\iota_{X_C,\Lambda_m}(v_i^*\gamma),\qquad
 \xi=(j^*)^{-1}\iota_{X_C,\Lambda_m}(v_i^*\gamma).
\]

We now compare the two pullbacks along the tilting projection. The
morphism of topoi $\pi_U$ pulls the sheaf represented by an open
$A\subseteq U_C$ back to the sheaf represented by $\pi_C^{-1}(A)$.
For a quasi-compact open this follows by applying the construction in
\cite[Prop.~7.16 and Th.~8.5(iii)--(v)]{Sch} to the open immersion.
The general case follows by covering $A$ by quasi-compact opens.

On each open where a transition function is constant, its pullback is
translation by the same element of $\Lambda_m$. Thus a trivializing
cover and the transition functions for $\pi_U^*\xi$ are
\[
 \big(\pi_C^{-1}(w^{-1}(A_\lambda))\big)_\lambda,\qquad
 t_{\lambda\mu}\circ w\circ\pi_C
 \quad\text{on the corresponding overlaps in }V.
\]

After pullback along $g_V$ the underlying continuous map is, by
\eqref{eq:graphmaps},
\[
  w\circ\pi_C\circ |g_V|
  =\widetilde v_i\circ\rho\circ b^{\an}\circ q_Y
  =u_i\circ q_Y.
\]
We have therefore obtained exactly the torsor representing
$\iota_{Y,\Lambda_m}(u_i^*\gamma)$. Under the comparison isomorphisms
at the endpoints, this proves
\[
 \Psi_m\big(\iota_{X_C,\Lambda_m}(v_i^*\gamma)\big)
       =\iota_{Y,\Lambda_m}(u_i^*\gamma).
\]
The equality is compatible with reduction in $m$. Passing to $\QQ_\ell$
proves \eqref{eq:comparison} and completes the proof of
Theorem~\ref{thm:transfer}.

\subsection{The topological constraints on the approximation}\label{subsec:constraints}

\begin{corollary}\label{cor:constraints}
On the same $Y$ as in Theorem~\ref{thm:transfer}, we have for every $i$
\[
 \iota_Y\big(u_i^*H^1_{\topo}(\Gamma)\big)=\Psi(W_i),\qquad
 \dim_{\QQ_\ell}\Psi(W_i)=2 .
\]
The image of $(u_i)_*:\pi_1^{\topo}(Y^{\an})\to\pi_1(\Gamma)$ is noncyclic.
Moreover, for any distinct indices $i_1,\ldots,i_s$ and classes
$\alpha_j\in W_{i_j}$,
\begin{equation}\label{eq:products}
 \alpha_1\smile\cdots\smile\alpha_s=0
 \quad\Longleftrightarrow\quad
 \Psi(\alpha_1)\smile\cdots\smile\Psi(\alpha_s)=0 .
\end{equation}
\end{corollary}

\begin{proof}
The equality and the dimension follow from \eqref{eq:comparison},
Proposition~\ref{prop:two} and injectivity of $\Psi$.
Thus $u_i^*$ has rank two. The space $Y^{\an}$ is connected by proper
GAGA and locally contractible, hence path connected. In degree one,
pullback is precomposition of homomorphisms from the fundamental
group to the additive group of $\QQ_\ell$. If the image of $(u_i)_*$
were cyclic, the pullback would factor through the space of
$\QQ_\ell$-valued characters of a cyclic group, of dimension at most one.
This contradicts the rank computation.
Finally, \eqref{eq:products} follows from multiplicativity and injectivity
of $\Psi$.
\end{proof}

\medskip
\noindent\textbf{Approximations over $K^\flat$.}
Suppose $Z$ is defined over $K^\flat$ and $|Z^{\ad}|\subseteq\pi^{-1}(|U|)$.
The coordinatewise power maps commute with extension of scalars.
Projection to level zero in the two towers therefore gives a commutative
square
\[
\begin{tikzcd}[column sep=huge,row sep=large]
 \lvert(\PP^N_{C^\flat})^{\ad}\rvert \arrow[r,"\pi_C"] \arrow[d] &
 \lvert(\PP^N_C)^{\ad}\rvert \arrow[d]\\
 \lvert(\PP^N_{K^\flat})^{\ad}\rvert \arrow[r,"\pi"'] &
 \lvert(\PP^N_K)^{\ad}\rvert.
\end{tikzcd}
\]
It follows that $\lvert(Z_{C^\flat})^{\ad}\rvert\subseteq\pi_C^{-1}(|U_C|)$.
Since dimension is unchanged by field extension, Corollary~\ref{cor:constraints}
applies to a $d$-dimensional approximation over $K^\flat$ after base change,
choice of a component and alteration.

We now have continuous maps to a graph and a collection of cup-product
relations on $Y$. In \S5 we will use the noncyclic images to obtain
morphisms to algebraic curves carrying these classes. For this we first
need a vanishing theorem for Frobenius pullback on surfaces.

\clearpage
\fancyhead[R]{\small\textsc{Frobenius vanishing on surfaces}}
\section{Frobenius vanishing on surfaces}\label{sec:frob}

In \S\ref{sec:tilting} we obtained maps from $Y^{\an}$ to a graph.
In \S5 we will associate to each such map a nonconstant morphism
$a:Y\to A$ to an abelian variety. Why should its image be a curve?
The graph will supply a Zariski dense set of line bundles $P\in\Pic^0(A)$
for which some class in $H^1(Y,a^*P)$ survives every Frobenius pullback.
The result below rules this out on a surface whose image has dimension two.

Throughout this section the ground field $\kappa$ is algebraically closed
of characteristic $p>0$. Write $\Fr_S$ for the absolute Frobenius of $S$.
Cohomology of a coherent sheaf is denoted by $H^j(S,-)$.

\begin{theorem}\label{thm:frob}
Let $S$ be a smooth integral projective surface and $a:S\to A$ a morphism
to an abelian variety with $\dim a(S)=2$. Put $B=A^\vee$.
There are an integer $e\geq1$ and a nonempty Zariski open subset
$B^\circ\subseteq B$ such that, for every $P\in B^\circ(\kappa)$,
\begin{equation}\label{eq:frobzero}
 (\Fr_S^e)^*:H^1(S,a^*P)\longrightarrow
                 H^1\big(S,(a^*P)^{\otimes p^e}\big)
 \quad\text{is zero}.
\end{equation}
Here $P$ also denotes the corresponding line bundle on $A$.
\end{theorem}

The conclusion concerns the map and requires no vanishing of the groups themselves.
For $p\ge3$, Filipazzi gives examples of surfaces where generic
vanishing fails \cite[Th.~1.4]{Fil}. Our argument draws on the work of
Hacon and Patakfalvi \cite[Lem.~3.1.2 and Cor.~3.1.4]{HP} and Baudin
\cite[Th.~3.1.4 and Lemmas~3.1.8(a), 3.1.11]{Bau} on Cartier modules.
We give a direct proof with one exponent on a nonempty open set.
A result for very general $P$ could miss every torsion point used in \S5.

\subsection{Lifting classes from the fibers}\label{subsec:liftclasses}

Let $\mathcal P$ be the normalized Poincar\'e bundle on $A\times B$.
On $S\times B$, with projections $r$ to $S$ and $q$ to $B$, put
\[
 \mathcal L=(a\times 1_B)^*\mathcal P,\qquad
 \mathcal D=\mathcal L\otimes q^*H,
\]
where $H$ is an ample line bundle on $B$ to be chosen. On the fiber
$i_P:S\hookrightarrow S\times B$ over $P$, the extra factor is just
the one-dimensional vector space $H|_P$. It gives us the freedom to
lift classes from the fibers to the product.

\begin{lemma}\label{lem:liftclasses}
One can choose $H$ and a nonempty open $B^\circ\subseteq B$ so that
for every $P\in B^\circ(\kappa)$ the restriction
\[
 i_P^*:H^1(S\times B,\mathcal D)\longrightarrow H^1(S,i_P^*\mathcal D)
\]
is surjective.
\end{lemma}

\begin{proof}
Choose $B^\circ$ where formation of $R^1q_*\mathcal L$ commutes with
base change to points. Such an open exists by generic cohomology and
base change. By Serre vanishing and global generation we can take $H$
sufficiently ample that
\[
 H^2(B,q_*\mathcal L\otimes H)=0,\qquad
 R^1q_*\mathcal L\otimes H\ \text{is globally generated}.
\]
By the projection formula and the low-degree Leray sequence, the
first condition makes the edge map below surjective. The second makes
evaluation surjective. Their composite is restriction to the fiber.
\[
 H^1(S\times B,\mathcal D)\twoheadrightarrow
 H^0(B,R^1q_*\mathcal L\otimes H)\twoheadrightarrow
 H^1(S,i_P^*\mathcal D). \qedhere
\]
\end{proof}

We fix $H$ and $B^\circ$ from now on. It suffices to prove
\begin{equation}\label{eq:prodvan}
             H^1(S\times B,\mathcal D^{\otimes m})=0
             \qquad(m\gg0).
\end{equation}
Indeed, for $m=p^e$ every class lifted by Lemma~\ref{lem:liftclasses}
will then be killed on the product, before we restrict back to $S$.

\subsection{Vanishing over the image}\label{subsec:exceptional}

The hypothesis on the dimension of $a(S)$ enters in the following lemma.

\begin{lemma}\label{lem:canonical}
Under the hypotheses of Theorem~\ref{thm:frob}, $R^1a_*\omega_S=0$.
\end{lemma}

\begin{proof}
Take the Stein factorization
$S\xrightarrow{g}T\xrightarrow{b}A$ \cite[Tag~\stag{03H0}]{Stacks}.
Here $b$ is finite, $g$ has connected fibers, and $T$ is a normal
projective surface. Indeed, over an affine open of $A$ meeting the
image, the ring defining $T$ is the ring of regular functions on an
open of the normal integral surface $S$, hence is integrally closed.
Since $a$ is generically finite onto its image, the generic fiber over
that image is $\operatorname{Spec}\kappa(S)$. Thus $\kappa(T)=\kappa(S)$
and $g$ is birational. It suffices to prove $R^1g_*\omega_S=0$.
This is Grauert--Riemenschneider vanishing for surfaces
\cite[Tag~\stag{0AXD}]{Stacks}, applied locally on $T$. We recall the argument.

Let $D$ be a nonzero effective divisor supported on curves contracted
by $g$. Pullback of an ample divisor on $T$ has positive square and is
orthogonal to $D$. Since $D$ meets an ample divisor on $S$ positively,
the Hodge index theorem gives $D^2<0$. Some integral component $E$ of
$D$ therefore satisfies $D\cdot E<0$. In the exact sequence
\[
 0\longrightarrow\cO_{D-E}(D-E)\longrightarrow\cO_D(D)
 \longrightarrow\cO_E(D)\longrightarrow0
\]
the last term has no global sections. Induction on the sum of the
multiplicities gives $H^0(D,\cO_D(D))=0$. Adjunction and duality on the
Cartier divisor $D$, including its multiplicities, now give
\begin{equation}\label{eq:exceptional}
 H^1(D,\omega_S|_D)^\vee
 = H^0(D,\omega_D\otimes\omega_S^{-1}|_D)
 \simeq H^0(D,\cO_D(D))=0.
\end{equation}

Let $t\in T$ be a closed point. If the fiber has dimension one, its
connectedness excludes isolated points. The reduced fiber is thus an
effective Cartier divisor $D_t$ on the smooth surface $S$. Over an
affine neighborhood of $t$ the ideals $I=\mathfrak m_t\cO_S$ and
$J=\cO_S(-D_t)$ satisfy $J^N\subseteq I\subseteq J$ for some $N$,
since $\sqrt I=J$. Their powers are cofinal. By the theorem on formal
functions \cite[Tag~\stag{02OD}]{Stacks},
\[
 \widehat{(R^1g_*\omega_S)_t}
   \simeq\varprojlim_n H^1(nD_t,\omega_S|_{nD_t})=0
\]
by \eqref{eq:exceptional}. For a zero-dimensional fiber all its
infinitesimal thickenings have vanishing $H^1$ as well. Coherence and
faithful flatness of completion give the assertion.
\end{proof}

\subsection{Vanishing on the product}\label{subsec:polarization}

We compute along $r:S\times B\to S$. The useful feature of this
calculation is that a \emph{fixed} isogeny splits the vector bundles
that occur for all large $m$.

Let $p_A,p_B$ denote the projections from $A\times B$. Set
\[
 \mathcal M=\mathcal P\otimes p_B^*H,\qquad
 E_m=p_{A*}(\mathcal M^{\otimes m}),\qquad V_m=E_m^\vee .
\]
Choose a rigidification of $H$ at the origin and let
$\phi:B\to A=B^\vee$ be the polarization $x\mapsto t_x^*H\otimes H^{-1}$.
It is finite and faithfully flat. For the addition map
$\sigma:B\times B\to B$ and projections $p_1,p_2$, the defining property
of the Poincar\'e bundle gives
\[
 (\phi\times 1_B)^*\mathcal P
 \simeq \sigma^*H\otimes p_1^*H^{-1}\otimes p_2^*H^{-1}.
\]
Tensoring with $p_2^*H$ cancels the last factor. Flat base change and
the automorphism $(x,y)\mapsto(x,x+y)$ over the first factor give
\[
 \phi^*R^jp_{A*}(\mathcal M^{\otimes m})
 \simeq H^{-m}\otimes_\kappa H^j(B,H^m).
\]
For $m\gg0$ the higher direct images vanish by Serre vanishing and
faithful flatness. Since $\mathcal M^{\otimes m}$ is flat over $A$,
$E_m$ is locally free and commutes with arbitrary base change
\cite[Tag~\stag{0D4E}]{Stacks}. Thus
\begin{equation}\label{eq:split}
            \phi^*V_m\simeq H^m\otimes_\kappa H^0(B,H^m)^\vee.
\end{equation}

As $\mathcal D=(a\times 1_B)^*\mathcal M$, base change along $a$ gives
$r_*(\mathcal D^{\otimes m})=a^*E_m$ with no higher direct images.
Surface duality and Lemma~\ref{lem:canonical} give
\begin{equation}\label{eq:reduceA}
 \begin{aligned}
 H^1(S\times B,\mathcal D^{\otimes m})
   &\simeq H^1(S,a^*E_m)\\
   &\simeq H^1(S,\omega_S\otimes a^*V_m)^\vee\\
   &\simeq H^1(A,a_*\omega_S\otimes V_m)^\vee .
 \end{aligned}
\end{equation}

\begin{lemma}\label{lem:asymptotic}
For any coherent sheaf $M$ on $A$ and all sufficiently large $m$,
$H^j(A,M\otimes V_m)=0$ for every $j>0$.
\end{lemma}

\begin{proof}
Put $E=\phi_*\cO_B$ and fix a very ample $\cO_A(1)$. We allow $p$ to
divide $\deg\phi$, so we avoid any use of a trace splitting.
For $n$ sufficiently large, global sections generate $E^\vee\otimes M(n)$.
Since $E$ is locally free of positive rank, evaluation
$E\otimes E^\vee\otimes M\to M$ is surjective, as one sees in a local
basis. We thus obtain a surjection $E(-n)^{\oplus b}\twoheadrightarrow M$.

Repeat this construction on the successive kernels for $\dim A$ steps
in total. The resulting finite list of twists is independent of $m$.
For each of them, finiteness of $\phi$, the projection formula and
\eqref{eq:split} give
\[
 H^j(A,E(-n)\otimes V_m)
 \simeq H^j(B,\phi^*\cO_A(-n)\otimes H^m)\otimes_\kappa H^0(B,H^m)^\vee.
\]
All these groups vanish for $j>0$ and $m$ sufficiently large by Serre
vanishing. To see the conclusion explicitly, set $M_0=M$, let $g=\dim A$
and write the kernel sequences as
\[
 0\longrightarrow M_{t+1}\longrightarrow E(-n_t)^{\oplus b_t}
     \longrightarrow M_t\longrightarrow0\qquad(0\le t<g).
\]
After tensoring by the locally free $V_m$, the long exact sequences give
\[
 H^j(A,M\otimes V_m)\simeq H^{j+g}(A,M_g\otimes V_m)=0
 \qquad(j>0). \qedhere
\]
\end{proof}

\subsection{One exponent for all fibers in an open set}\label{subsec:uniform}

\begin{proof}[Proof of Theorem~\ref{thm:frob}]
Apply Lemma~\ref{lem:asymptotic} to $M=a_*\omega_S$ in
\eqref{eq:reduceA}. This proves \eqref{eq:prodvan}. Choose $e\ge1$
with $m=p^e$ sufficiently large and put $Q=S\times B$.
For every $P\in B^\circ(\kappa)$, naturality of absolute Frobenius
gives $\Fr_Q^e\circ i_P=i_P\circ\Fr_S^e$ as morphisms of schemes
\cite[Tag~\stag{0CC6}]{Stacks}. Hence the following diagram of abelian
groups commutes.
\begin{equation}\label{eq:frobsquare}
\begin{tikzcd}[column sep=large,row sep=large]
 H^1(Q,\mathcal D) \arrow[r,"{(\Fr_Q^e)^*}"] \arrow[d,two heads,"i_P^*"'] &
 H^1(Q,\mathcal D^{\otimes m})=0 \arrow[d,"i_P^*"]\\
 H^1(S,i_P^*\mathcal D) \arrow[r,"{(\Fr_S^e)^*}"'] &
 H^1(S,(i_P^*\mathcal D)^{\otimes m}).
\end{tikzcd}
\end{equation}
The horizontal maps are $p^e$-semilinear. The left arrow is surjective
by Lemma~\ref{lem:liftclasses}, so the bottom arrow is zero. Trivialize
$H|_P$ and use the induced trivialization of its $m$th power. This
identifies the bottom arrow with \eqref{eq:frobzero}.
\end{proof}

\clearpage
\fancyhead[R]{\small\textsc{Morphisms to curves and dominance}}
\section{Morphisms to curves and dominance}\label{sec:dominance}

Put $F=C^\flat$. For each $i$, Corollary~\ref{cor:constraints} gives
a continuous map $u_i:Y^{\an}\to\Gamma$ with noncyclic image on
fundamental groups. We first treat one such map, suppressing the index.
Our aim is to exhibit a single algebraic curve from which \emph{all}
the classes associated with that map can be pulled back.

\begin{theorem}\label{thm:curve}
Let $Y$ be a smooth integral projective variety over $F$ and let
$u:Y^{\an}\to\Gamma$ be a continuous map to a finite connected graph.
Suppose that the image of
\[
 u_*:\pi_1^{\topo}(Y^{\an})\longrightarrow\pi_1(\Gamma)
\]
is noncyclic. There exist a smooth integral projective curve $E/F$
and a surjective morphism $f:Y\to E$ such that
\begin{equation}\label{eq:curvepull}
       \iota_Y\big(u^*H^1_{\topo}(\Gamma)\big)
       \ \subseteq\ f^*H^1_{\et}(E).
\end{equation}
\end{theorem}

In characteristic zero, Beauville \cite[Th.~2.2]{Bea} and van Dobben de
Bruyn \cite[Prop.~1.12]{vdB} relate nonvanishing of $H^1$ for line bundles
to fibrations over curves. Here each finite character of the image of
$u_*$ gives a torsion line bundle and a cyclic cover of $Y$. The bundles
determine a map to an abelian variety. Frobenius on the covers, together
with Theorem~\ref{thm:frob}, forces its image to be a curve.

\subsection{Characters and the Albanese quotient}\label{subsec:characters}

Fix base points and write $G=\operatorname{im}(u_*)$. As a subgroup
of a free group, $G$ is free. It is finitely generated because
$Y^{\an}$ has finite homotopy type. Write $s$ for its rank, so $s\ge2$.

Every character $\chi:G\to\mu_{\ell^\infty}(F)$ has finite image.
Choose a power $m$ of $\ell$ killing the image. Let $L_\chi$ be the
line bundle corresponding to $\chi$ under the composite
\begin{equation}\label{eq:characters}
 \Hom(G,\mu_m(F))\hookrightarrow H^1_{\topo}(Y^{\an},\mu_m(F))
 \hookrightarrow H^1_{\et}(Y,\mu_m)\xrightarrow{\ \sim\ }\Pic(Y)[m].
\end{equation}
The first map is precomposition with the surjection onto $G$, the
second is the torsor comparison of \S\ref{subsec:torsors}, and the
last is Kummer theory \cite[Tag~\stag{03PK}]{Stacks}, since
$H^0(Y,\cO_Y^\times)=F^\times$ is divisible. Enlarging $m$ by the
inclusion $\mu_m\subset\mu_{\ell m}$ leaves the transition functions
in $\mathbf G_m$ unchanged. Hence the resulting subgroup is
\[
 \Delta=\{L_\chi:\chi\in\Hom(G,\mu_{\ell^\infty}(F))\}
 \ \simeq\ (\QQ_\ell/\Z_\ell)^s .
\]
Since $\NS(Y)$ is finitely generated \cite[Th.~7.3(i)]{CJLO},
the image of the divisible group $\Delta$ in it vanishes. Let
\[
             B=\overline{\Delta}^{\,\mathrm{Zar}}_{\mathrm{red}}
                 \subseteq\Pic^0(Y)_{\mathrm{red}} .
\]
The closure is a subgroup, and it is connected since $\Delta$ has zero
image in its finite component group. Over the perfect field $F$ this
reduced group is smooth. Thus $B$ is an abelian subvariety of positive
dimension, as $\Delta$ is infinite.

Set $A=B^\vee$. Dualizing the inclusion of $B$ and choosing a base point
on $Y$ gives the composite
\begin{equation}\label{eq:alb}
              a:Y\longrightarrow\Alb(Y)\longrightarrow A .
\end{equation}
By Picard--Albanese duality \cite[Props.~6.2.1--6.2.2]{Bri}, the map
$a^*:\Pic^0(A)=B\to\Pic^0(Y)_{\mathrm{red}}$ is the given inclusion.
In particular $a$ is nonconstant. For each $\chi$ write $P_\chi\in B(F)$
for the unique point with $a^*P_\chi\simeq L_\chi$. The points $P_\chi$
with $\chi\ne1$ are Zariski dense in $B$.

\subsection{Cyclic covers and Frobenius}\label{subsec:cyclic}

For a cyclic cover of a bouquet of $s\ge2$ circles, every character
of the deck group occurs in degree one after extending scalars to $F$.
We start with $\FF_p$ coefficients so that we can use Artin--Schreier
theory to control Frobenius.

\begin{proposition}\label{prop:survival}
For every nontrivial $\chi$ there is a class $v_\chi\in H^1(Y,L_\chi)$
such that
\begin{equation}\label{eq:persist}
 (\Fr_Y^j)^*v_\chi\ne0\quad\text{in } H^1(Y,L_\chi^{\otimes p^j})
 \qquad\text{for every }j\ge0 .
\end{equation}
\end{proposition}

\begin{proof}
Take $m$ to be the exact order of $\chi$, put $J=\mu_m(F)$ and let
$G'=\ker\chi$. The surjection $G\to J$ determines a connected topological
$J$-cover of $Y^{\an}$, which algebraizes to a finite \'etale cover
$b:T\to Y$ by \S\ref{subsec:torsors}. The subgroup of $\pi_1^{\topo}(Y^{\an})$
corresponding to this cover maps onto $G'$. Hence we have $J$-equivariant
injections
\begin{equation}\label{eq:deck}
 H^1(G',\FF_p)\incl H^1_{\topo}(T^{\an},\FF_p)
                  \incl H^1_{\et}(T,\FF_p).
\end{equation}
Here $J$ acts by deck transformations and on the first term by the
corresponding conjugation action. Inner automorphisms of $G'$ act
trivially on its characters.

\smallskip
\noindent\emph{The characters in the cover.}
Realize $G$ as the fundamental group of a bouquet of $s$ circles.
The connected cover for $G'$ has one free $J$-orbit of vertices and
$s$ free $J$-orbits of oriented edges. The cellular cochain sequence
after extension of scalars to $F$ is
\[
 0\longrightarrow F\longrightarrow F[J]\longrightarrow F[J]^s
 \longrightarrow H^1(G',\FF_p)\otimes_{\FF_p}F\longrightarrow0 .
\]
Since $p\nmid m$, the representations are semisimple. Thus
\begin{equation}\label{eq:regular}
 H^1(G',\FF_p)\otimes_{\FF_p}F\simeq F\oplus F[J]^{s-1}.
\end{equation}
Every character occurs. This is where we need $s\ge2$.

\smallskip
\noindent\emph{Classes surviving Frobenius.}
As $T$ is proper and connected, the Artin--Schreier sequence
\cite[Tag~\stag{0A3J}]{Stacks} identifies
\[
 H^1_{\et}(T,\FF_p)
   \simeq \ker\big(\Fr_T^*-1:H^1(T,\cO_T)\to H^1(T,\cO_T)\big).
\]
Indeed $z\mapsto z^p-z$ is surjective on $H^0(T,\cO_T)=F$.
The induced map $H^1_{\et}(T,\FF_p)\otimes_{\FF_p} F\to H^1(T,\cO_T)$
is injective. To see this, take a shortest $F$-linear relation among
$\FF_p$-independent fixed vectors and normalize the first coefficient
to one. Applying Frobenius and subtracting gives a shorter relation
unless every coefficient lies in $\FF_p$, which is impossible.

It follows from \eqref{eq:deck} and \eqref{eq:regular} that
$H^1(T,\cO_T)$ contains a $J$-stable subspace in which every character
occurs and on which Frobenius is bijective. Indeed, on the span of the
fixed vectors Frobenius simply raises the coefficients to the $p$th
power, and $F$ is perfect.

\smallskip
\noindent\emph{The eigenspace for $L_\chi$.}
View $T$ as a right $J$-torsor. For \'etale local sections
$s_\nu=s_\lambda g_{\lambda\nu}$ we use frames
$e_\nu=g_{\lambda\nu}e_\lambda$ for $L_\chi$. Write a point locally
as $s_\lambda t_\lambda$. Then
$t_\nu^{-1}=g_{\lambda\nu}t_\lambda^{-1}$, so the functions
$t_\lambda^{-1}$ generate the summand $L_\chi$ of $b_*\cO_T$.
Right translation by $z\in J$ acts on it by pullback as $z^{-1}$.
Since $b$ is finite, this identifies
\[
 H^1(Y,L_\chi)=H^1(T,\cO_T)_{z\mapsto z^{-1}}.
\]
Taking $p$th powers carries $t_\lambda^{-1}$ to $t_\lambda^{-p}$.
On cohomology the resulting map from this summand to the one of
weight $z\mapsto z^{-p}$ is exactly pullback
$H^1(Y,L_\chi)\to H^1(Y,L_\chi^{\otimes p})$ by $\Fr_Y$.
Choose a nonzero vector of weight $z\mapsto z^{-1}$ in the subspace
just constructed. Its successive weights may change, but all of its
Frobenius iterates are nonzero. This proves \eqref{eq:persist}.
\end{proof}

\subsection{Why the image is a curve}\label{subsec:whycurve}

If $Y$ were a surface and $\dim a(Y)=2$, the dense set of points
$P_\chi$ would meet the open set in Theorem~\ref{thm:frob}, contradicting
Proposition~\ref{prop:survival}. In higher dimension we must choose the
surface \emph{before} choosing the character. The open set given by the
theorem depends on the surface.

\begin{lemma}\label{lem:cut}
If $\dim a(Y)\ge2$, there is a smooth integral projective surface
$S\subseteq Y$ with $\dim a(S)=2$ such that restriction is injective
\[
 H^1(Y,a^*P)\incl H^1\big(S,(a|_S)^*P\big)
             \qquad\text{for all }P\in B(F).
\]
\end{lemma}

\begin{proof}
If $\dim Y=2$, take $S=Y$. Otherwise we cut down one dimension at a
time. Suppose $V\subseteq Y$ is smooth, integral and projective,
$r=\dim V\ge3$, and $\dim a(V)\ge2$. Write $a_V=a|_V$, and choose a
very ample divisor $H$ on $V$. We claim that for all sufficiently
large $n$, uniformly in $P\in B(F)$,
\begin{equation}\label{eq:uniformcut}
 H^1\big(V,a_V^*P\otimes\cO_V(-nH)\big)^\vee
 \simeq H^{r-1}\big(V,\omega_V\otimes a_V^*P^{-1}\otimes\cO_V(nH)\big)=0 .
\end{equation}
The isomorphism is Serre duality. Using the Poincar\'e bundle
$\mathcal P$ on $A\times B$, we realize the bundles
$\omega_V\otimes a_V^*P^{-1}$ as the fibers of
\[
 \operatorname{pr}_V^*\omega_V\otimes
           (a_V\times 1_B)^*\mathcal P^{-1}\quad\text{on }V\times B.
\]
This family is flat over $B$. Serre vanishing gives a bound on
Castelnuovo--Mumford regularity for each fiber. For a fixed bound the
finitely many vanishings defining regularity persist on an open
neighborhood by semicontinuity. Quasi-compactness of $B$ and
monotonicity of regularity give one bound for all fibers, proving
\eqref{eq:uniformcut}.

Fix such an $n$ and take a general $V'\in|nH|$. Bertini gives smoothness
and integrality. The restriction sequence and \eqref{eq:uniformcut}
give injectivity on $H^1$ for all the indicated bundles at once.
To see that $\dim a(V')\ge2$, first suppose that the generic fiber
over $a(V)$ has positive dimension. An ample divisor meets this proper
fiber, so $V'$ dominates $a(V)$. If $a_V$ is generically finite onto
its image, a general $V'$ meets the dense open where $a_V$ is
quasi-finite. Then $\dim a(V')=r-1\ge2$. Iteration gives the required
surface.
\end{proof}

Suppose now that $\dim a(Y)\ge2$ and take $S$ as in Lemma~\ref{lem:cut}.
Apply Theorem~\ref{thm:frob} to $a_S=a|_S$. Choose $\chi\ne1$ with
$P_\chi\in B^\circ(F)$ and put $m=p^e$ for the exponent in that
theorem. Naturality gives
\begin{equation}\label{eq:contradiction}
\begin{tikzcd}[column sep=large,row sep=large]
 H^1(Y,L_\chi) \arrow[d,hook,"\mathrm{res}"'] \arrow[r,"{(\Fr_Y^e)^*}"] &
 H^1(Y,L_\chi^{\otimes m}) \arrow[d,hook,"\mathrm{res}"]\\
 H^1(S,L_\chi|_S) \arrow[r,"0"'] & H^1(S,L_\chi^{\otimes m}|_S).
\end{tikzcd}
\end{equation}
The right arrow is injective because $P_\chi^{\otimes m}$ also lies
in $B(F)$. The top arrow must therefore kill $v_\chi$, contradicting
\eqref{eq:persist}. Since $a$ is nonconstant, $\dim a(Y)=1$.

\subsection{Recovering the graph classes}\label{subsec:recover}

\begin{proof}[Proof of Theorem~\ref{thm:curve}]
Let $E$ be the normalization of the reduced image of $a$. By normality
of $Y$ we obtain a factorization
\[
               Y\xrightarrow{\ f\ }E\xrightarrow{\ j\ }A .
\]
The curve $E$ is smooth, integral and projective over $F$, and $f$ is
surjective. It remains to show that the graph classes belong to
$a^*H^1_{\et}(A)$.

Choose compatible primitive roots $\zeta_n\in\mu_{\ell^n}(F)$ with
$\zeta_{n+1}^{\ell}=\zeta_n$. These identify $\Z_\ell$ with
$\Z_\ell(1)$. For $V=Y,A$, the Kummer sequence gives functorial
identifications
\[
 H^1_{\et}(V,\Z_\ell(1))\simeq
 \varprojlim_n\Pic(V)[\ell^n]\simeq T_\ell\Pic^0(V)_{\mathrm{red}} .
\]
The transition maps on line bundles are $\ell$th tensor powers.
The last isomorphism follows since the finitely generated group
$\NS(V)$ has zero Tate module. Under these identifications $a^*$ becomes
the inclusion $T_\ell B\hookrightarrow T_\ell\Pic^0(Y)_{\mathrm{red}}$.

Take $\gamma\in H^1_{\topo}(\Gamma,\Z_\ell)$ and regard it as an
additive character of $\pi_1(\Gamma)$. Its reduction modulo $\ell^n$,
restricted to $G$, defines
\[
        \chi_n(g)=\zeta_n^{\,\gamma(g)\bmod\ell^n}\qquad(g\in G).
\]
By construction \eqref{eq:characters}, the Kummer class of $u^*\gamma$
at level $n$ corresponds to $L_{\chi_n}\in B[\ell^n](F)$.
Moreover $\chi_{n+1}^\ell=\chi_n$, so
$L_{\chi_{n+1}}^{\otimes\ell}\simeq L_{\chi_n}$.
The system thus belongs to $T_\ell B$. Undoing the twist and inverting
$\ell$ gives
\[
 \iota_Y\big(u^*H^1_{\topo}(\Gamma)\big)
 \subseteq a^*H^1_{\et}(A)=f^*j^*H^1_{\et}(A)
 \subseteq f^*H^1_{\et}(E),
\]
as required.
\end{proof}

Applying Theorem~\ref{thm:curve} to all the $u_i$ of
Corollary~\ref{cor:constraints} now gives smooth integral projective
curves $D_i/F$ and surjective morphisms
\begin{equation}\label{eq:allcurves}
 f_i:Y\longrightarrow D_i,\qquad
 \Psi(W_i)=\iota_Y\big(u_i^*H^1_{\topo}(\Gamma)\big)
             \subseteq f_i^*H^1_{\et}(D_i).
\end{equation}
All the $f_i$ have the same source $Y$, so we can form their joint maps.

\subsection{Detecting dominance by cup products}\label{subsec:cup}

We need a criterion that applies to the $g_{i,C}$ and the $f_i$ alike.
In \eqref{eq:allcurves} we know the classes on $Y$ have topological
origin. We have made no such assertion about their lifts to $D_i$.

\begin{proposition}\label{prop:cup}
Let $V$ be a smooth integral projective $d$-fold over $C$ or $F$.
For $1\le i\le d$ let $h_i:V\to E_i$ be morphisms to smooth integral
projective curves. Suppose $\beta_i\in H^1_{\et}(E_i)$ satisfy
\[
      0\ne\alpha_i=h_i^*\beta_i\in
             \iota_V\big(H^1_{\topo}(V^{\an})\big).
\]
Then
\begin{equation}\label{eq:cup}
 h=(h_1,\ldots,h_d):V\longrightarrow\prod_{i=1}^d E_i
 \ \text{is dominant}
 \quad\Longleftrightarrow\quad
 \alpha_1\smile\cdots\smile\alpha_d\ne0 .
\end{equation}
\end{proposition}

\begin{proof}
Recall that if $q:R\to V$ is dominant and generically finite between
smooth integral projective varieties of the same dimension, then
$q^*$ is injective on $\QQ_\ell$-cohomology. Indeed, the projection
formula and Poincar\'e duality give $q_*q^*=(\deg q)\,\mathrm{id}$,
including the inseparable degree. If $h$ is dominant, it is generically
finite. The K\"unneth formula makes the external product of the nonzero
$\beta_i$ nonzero. Its pullback along $h$ is the desired cup product.

Suppose now that the reduced image $M=h(V)$ has dimension
$r<d$. We cannot conclude that $H^d_{\et}(M)=0$ from this inequality.
Instead, choose an integral multisection $T\subseteq V$ over $M$ by
taking the reduced closure of a closed point of the generic fiber.
Then $\dim T=r$. Write $\tau:T\hookrightarrow V$ for the inclusion.
Since $T^{\an}$ retracts onto a finite simplicial complex of dimension
at most $r$ \cite[Th.~14.2.4]{HL}, we have
\[
                         H^d_{\topo}(T^{\an})=0.
\]
This also holds when $T$ is singular. Write
$\alpha_i=\iota_V(\delta_i)$. Functoriality and compatibility with cup
products in \S\ref{subsec:torsors} show that
\begin{equation}\label{eq:zeroT}
 \tau^*(\alpha_1\smile\cdots\smile\alpha_d)=0,
\end{equation}
since this is the comparison image of
$(\tau^{\an})^*(\delta_1\smile\cdots\smile\delta_d)$.

To return to $V$, take a component of $V\times_M T$ dominating $V$
and a smooth integral projective alteration $R$ of its reduction
\cite[Th.~4.1]{dJ}. We obtain a commutative square
\[
\begin{tikzcd}[column sep=large,row sep=large]
 R \arrow[r,"j"] \arrow[d,"q"'] & T \arrow[d,"h|_T"]\\
 V \arrow[r,"h"'] & M .
\end{tikzcd}
\]
The generic fiber of $V\times_M T\to V$ is nonempty and finite, so
$q$ is dominant and generically finite.
For each $i$ the equality $h_i\circ q=h_i\circ\tau\circ j$ gives
\[
 q^*\alpha_i=(h_i\circ q)^*\beta_i
             =(h_i\circ\tau\circ j)^*\beta_i=j^*\tau^*\alpha_i .
\]
Taking products and applying \eqref{eq:zeroT} gives
$q^*(\alpha_1\smile\cdots\smile\alpha_d)=0$. Injectivity of $q^*$
finishes the proof.
\end{proof}

\subsection{Comparison of the two families}\label{subsec:families}

Return to the $d$-fold $X$ of \S\ref{sec:construction}, and suppose
that a $d$-dimensional approximation exists for the neighborhood of
Theorem~\ref{thm:transfer}. Choose $0\ne\alpha_i\in W_i$ for each $i$.
For $I=\{i_1<\cdots<i_d\}$ write
$\alpha_I=\alpha_{i_1}\smile\cdots\smile\alpha_{i_d}$.

\begin{theorem}\label{thm:dominance}
The morphisms $f_i$ in \eqref{eq:allcurves} satisfy, for every $I$ of size $d$,
\begin{equation}\label{eq:equiv}
 (g_{i,C})_{i\in I}:X_C\longrightarrow D_C^I\ \text{is dominant}
 \quad\Longleftrightarrow\quad
 (f_i)_{i\in I}:Y\longrightarrow\prod_{i\in I}D_i\ \text{is dominant}.
\end{equation}
\end{theorem}

\begin{proof}
Proposition~\ref{prop:two} and \eqref{eq:allcurves} give the hypotheses
of Proposition~\ref{prop:cup} for $\alpha_i$ on $X_C$ and $\Psi(\alpha_i)$
on $Y$, respectively. Applying it on both sides of \eqref{eq:products}
gives
\[
\begin{aligned}
 (g_{i,C})_{i\in I}\ \text{is dominant}
 &\Longleftrightarrow\ \alpha_I\ne0\\
 &\Longleftrightarrow\ \Psi(\alpha_{i_1})\smile\cdots\smile
                            \Psi(\alpha_{i_d})\ne0\\
 &\Longleftrightarrow\ (f_i)_{i\in I}\ \text{is dominant}.
\end{aligned}\qedhere
\]
\end{proof}

We conclude by expressing this condition entirely in terms of the
linear space $L$ and projections of a variety in characteristic $p$.

\begin{corollary}\label{cor:projections}
Under the same assumption there is an integral $d$-fold
$W\subseteq(\PP^1_F)^n$ such that for every $I\subseteq\{1,\ldots,n\}$
of size $d$,
\begin{equation}\label{eq:matroidfree}
 \operatorname{pr}_I:\overline L_C\longrightarrow(\PP^1_C)^I
 \ \text{is dominant}
 \quad\Longleftrightarrow\quad
 \operatorname{pr}_I:W\longrightarrow(\PP^1_F)^I
 \ \text{is dominant}.
\end{equation}
\end{corollary}

\begin{proof}
Choose a finite surjective morphism $h_i:D_i\to\PP^1_F$ for each $i$.
Let $W$ be the reduced image of the composite
\[
 Y\xrightarrow{\ (f_i)_{i=1}^n\ }\prod_{i=1}^n D_i
   \xrightarrow{\ \prod_i h_i\ }(\PP^1_F)^n .
\]
It is closed and integral since $Y$ is projective and integral.
For each $I$, composing with $\prod_{i\in I}h_i$ preserves the
dimension of the image. Thus \eqref{eq:matroidfree} follows from
Theorem~\ref{thm:dominance} and Lemma~\ref{lem:projections}.

Finally, the restrictions of the $n$ coordinate linear forms span
$L^\vee$ since $L\hookrightarrow k^n$ is injective. Some $d$ of them
form a basis, so for the corresponding $I$ the projection
$L\to\mathbf A_k^I$ is an isomorphism. Hence $\overline L_C$ projects
dominantly onto those $d$ factors, and so does $W$. This gives
$d\le\dim W\le\dim Y=d$.
\end{proof}

The only remaining choice is the linear space $L$. In \S6 we will
choose it so that no integral $d$-fold in characteristic $p$ can have
the dominant projections prescribed by \eqref{eq:matroidfree}.

\clearpage
\fancyhead[R]{\small\textsc{Construction of the counterexample}}
\section{Construction of the counterexample}\label{sec:counterexample}

\subsection{The algebraic form of the obstruction}\label{subsec:independence}

We first state the consequence of \cite[Prop.~12]{CV} that we need.

\begin{theorem}[Cartwright--Varghese, reformulated]\label{thm:cv}
For every prime $p$ there exist a number field $E$, integers $n\ge d\ge3$
and nonzero linear forms
\[
             \lambda_1,\ldots,\lambda_n\in(E^d)^\vee
\]
spanning $(E^d)^\vee$ with the following property. No field extension
$\Omega/F$ of characteristic $p$ contains elements $z_1,\ldots,z_n$
such that, for every $J\subseteq\{1,\ldots,n\}$,
\begin{equation}\label{eq:algebraic}
 (\lambda_j)_{j\in J}\ \textnormal{linearly independent over }E
 \ \Longleftrightarrow\
 (z_j)_{j\in J}\ \textnormal{algebraically independent over }F .
\end{equation}
\end{theorem}

\begin{proof}
A finite matroid specifies which subsets of a finite set of labels
are independent. A linear representation realizes these independent
sets by linearly independent families of vectors. An algebraic
representation does the same with algebraically independent families
of field elements.

Cartwright and Varghese show that one can prescribe the same set of
characteristics for both kinds of representation, consisting of zero
and any cofinite set of primes. Taking all primes other than $p$, we
obtain a matroid that has a linear representation in characteristic
zero and no algebraic representation in characteristic $p$.

Choose such a linear representation and discard the zero vectors.
Any algebraic representation of the remaining labels would extend to
all labels by assigning constants to those discarded.
Writing $d$ for the dimension of the span, we may thus regard the
vectors as nonzero linear forms in $d$ variables over a field of
characteristic zero.

We must have $d\ge3$. In dimension at most two, independence of
nonzero forms is determined by which pairs are proportional. Over an
infinite field $F$ of characteristic $p$ we could choose a distinct line
in $(F^d)^\vee$ for each proportionality class and a nonzero form on
each line. Evaluating these forms on algebraically independent variables
$t_1,\ldots,t_d$ would realize exactly the same independent subfamilies
in $F(t_1,\ldots,t_d)$.

It remains to choose the coefficients in a number field. Write the
forms as the rows of an $n\times d$ matrix. A set of $d$ rows is a basis precisely
when the corresponding minor is nonzero. Every independent
subfamily of rows extends to such a basis, so prescribing which maximal
minors vanish and which do not preserves all independence relations.
These conditions define a nonempty locally closed subscheme of
$\mathbf A^{nd}_{\QQ}$. A closed point gives the required forms over
its residue field $E$, a finite extension of $\QQ$.
\end{proof}

\clearpage
\subsection{The geometric form of the obstruction}\label{subsec:chooseL}

We now translate Theorem~\ref{thm:cv} into the language of
Corollary~\ref{cor:projections}. The linear forms will be the coordinates
of $L$, and the elements $z_i$ would be the coordinates of the generic
point of $W$. For a related use of coordinate projections to recover
algebraic matroids in tropical geometry, see Yu \cite[Lem.~2]{Yu}.
As in \S5, put $F=C^\flat$.

\begin{proposition}\label{prop:noW}
There exist a finite extension $k_0/\QQ_p$ and a linear $d$-plane
$L\subseteq\mathbf A^n_{k_0}$, with $d\ge3$ and every coordinate
nonconstant, for which no integral $d$-fold $W\subseteq(\PP^1_F)^n$
satisfies the following equivalence for every $I$ of size $d$.
\begin{equation}\label{eq:geometric}
 \operatorname{pr}_I:\overline L_C\longrightarrow(\PP^1_C)^I
 \ \text{is dominant}\quad\Longleftrightarrow\quad
 \operatorname{pr}_I:W\longrightarrow(\PP^1_F)^I
 \ \text{is dominant}.
\end{equation}
\end{proposition}

\begin{proof}
Choose $E$ and the $\lambda_i$ of Theorem~\ref{thm:cv}. Embed $E$ into
$\overline{\QQ}_p$ and take a finite extension $k_0/\QQ_p$ containing
its image. Define $L$ as the image of the linear map
\begin{equation}\label{eq:plane}
 \mathbf A^d_{k_0}\incl\mathbf A^n_{k_0},
 \qquad t\longmapsto\big(\lambda_1(t),\ldots,\lambda_n(t)\big).
\end{equation}
This map is injective because the forms span the dual, and no coordinate
is constant because each form is nonzero. For $|I|=d$ the projection
on $L$ is given by the $d$ forms indexed by $I$. Since $L_C$ is dense
in $\overline L_C$ and linear independence is preserved by field extension,
\begin{equation}\label{eq:linearprojection}
 \operatorname{pr}_I:\overline L_C\to(\PP^1_C)^I\ \text{is dominant}
 \quad\Longleftrightarrow\quad
 (\lambda_i)_{i\in I}\ \text{is a basis of }(E^d)^\vee .
\end{equation}

Suppose $W$ satisfies \eqref{eq:geometric}. Each $\lambda_i$ belongs
to a basis chosen from the given forms. Thus every coordinate of $W$
occurs in a dominant projection and is nonconstant. The standard
affine chart meets $W$ in a dense open subset, whose coordinates
$z_1,\ldots,z_n$ generate $F(W)$ over $F$. For $|I|=d$ we have
\begin{equation}\label{eq:algprojection}
 \operatorname{pr}_I:W\to(\PP^1_F)^I\ \text{is dominant}
 \quad\Longleftrightarrow\quad
 (z_i)_{i\in I}\ \text{is a transcendence basis of }F(W)/F .
\end{equation}
Indeed, the projected image has function field $F(z_i:i\in I)$,
and $\operatorname{trdeg}_F F(W)=d$.

Combining \eqref{eq:linearprojection} and \eqref{eq:algprojection}
with \eqref{eq:geometric} shows that the same $d$-element sets index
the bases on both sides. Since the $\lambda_i$ span the dual and the
$z_i$ generate the field, every independent subfamily on either side
extends to a basis chosen from that family. Thus \eqref{eq:algebraic}
holds for \emph{every} $J$ with $\Omega=F(W)$, contradicting
Theorem~\ref{thm:cv}.
\end{proof}

\subsection{Proof of the main theorem}\label{subsec:proofmain}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take the plane $L$ of Proposition~\ref{prop:noW}. Apply
\S\ref{subsec:lift} to $L$ and the map $h:D\to\PP^1$ of
\S\ref{subsec:curve}. After a finite extension $k/k_0$ we obtain a
smooth geometrically integral projective $d$-fold $X/k$ by resolving
the reduction of a component of $D^n\times_{(\PP^1_k)^n}\overline L$
dominating $\overline L$. This extension leaves $\overline L_C$ unchanged.

Form $K$ from $k$ as in \S1.1. Fix any closed immersion
$X\hookrightarrow\PP^N_k$ and take $U$ as in Theorem~\ref{thm:transfer}.
If a $d$-dimensional approximation existed over $K^\flat$, its base
change to $F$ would be an approximation over $F$ by
\S\ref{subsec:constraints}. It therefore suffices to rule out a closed
subscheme $Z\subseteq\PP^N_F$ satisfying
\[
         \dim Z=d,\qquad |Z^{\ad}|\subseteq\pi_C^{-1}(|U_C|).
\]
For such a $Z$, Corollary~\ref{cor:projections} would give an integral
$d$-fold $W\subseteq(\PP^1_F)^n$ satisfying \eqref{eq:geometric} for
every $I$ of size $d$. This contradicts Proposition~\ref{prop:noW}.
\end{proof}

\clearpage
\subsection{Birational models and toric embeddings}\label{subsec:persistence}

The only data from the resolution used to prescribe the dominant
projections are the joint images of the maps to $D_C$. These images
are unchanged under a dominant rational map.

\begin{corollary}\label{cor:persistence}
Let $k'/k$ be a finite extension and $X'/k'$ a smooth geometrically
integral projective $d$-fold admitting a dominant rational map
$X'\dashrightarrow X_{k'}$. Then the conclusion of
Theorem~\ref{thm:main} holds for $X'$ over $k'$.
In particular it holds for every smooth projective birational model of $X$.
\end{corollary}

\begin{proof}
Over $C$, compose the rational map with each $g_{i,C}:X_C\to D_C$.
Embed $D_C$ in its Jacobian using a $C$-point. By Weil's extension
theorem \cite[Th.~4.1.2]{Bri}, the composite to the Jacobian extends
to a morphism on $X'_C$. Its image lies in the closed curve $D_C$ by
density, giving $g'_i:X'_C\to D_C$. Dominance of the rational map and
properness give
\[
             (g'_i)_{i\in I}(X'_C)=(g_{i,C})_{i\in I}(X_C)
             \qquad\text{for every }I .
\]
In particular every $g'_i$ is surjective. Proposition~\ref{prop:two}
therefore gives two graph classes for each $g'_i$. For any embedding of
$X'$ over $k'$, the arguments of \S\S\ref{sec:tilting}--\ref{sec:dominance}
apply to these maps over $C$. The equality of joint images gives the
same dominant projections in \eqref{eq:matroidfree}, again contradicting
Proposition~\ref{prop:noW}.
\end{proof}

We can now return to the observation in Scholze's ICM article
\cite[p.~469]{ICM}. A toric embedding into projective space can be chosen
to commute with the tilting projections.

\begin{corollary}\label{cor:toric}
Neither $X$ nor any $X'$ as in Corollary~\ref{cor:persistence} admits
an embedding as a set-theoretic complete intersection in a smooth
projective toric variety, even over $\bar k$.
\end{corollary}

\begin{proof}
Suppose such an embedding exists over $\bar k$. The split toric
variety with fan $\Sigma$, the embedding and the hypersurfaces cutting
out its image descend to a finite extension, since they are of finite
presentation and equality of closed sets can be checked over $\bar k$.
By Corollary~\ref{cor:persistence} we may denote this larger field by
$k$ and form $K$ from it. Write $V\hookrightarrow T_{\Sigma,k}$
for the resulting embedding.

Choose a very ample invariant divisor on $T_{\Sigma,k}$ and use the
character basis of its sections \cite[Def./Prop.~8.4]{Sch} to obtain a
closed immersion $j:T_{\Sigma,k}\hookrightarrow\PP^N_k$.
The same characters define a closed immersion $j^\flat$ over $K^\flat$.
Indeed, the chart of a maximal cone $\sigma$ is the locus where the
coordinate of the corresponding vertex $u_\sigma$ is nonzero. The
coordinate ratios pull back to $\chi^{u-u_\sigma}$. Since $j$ is a
closed immersion, these monomials generate the chart algebra
$k[\sigma^\vee\cap M_T]$, with $M_T$ the character lattice. Linear
independence of monomials implies that the $u-u_\sigma$ generate the
monoid itself. The same charts and generators thus work over $K^\flat$.
Compare \cite[proof of Prop.~6.1.10]{CLS}.

On these charts the map on monomials extends to their $p$-power roots
by the same map of exponents. Thus the construction of the perfectoid
toric towers in \cite[Th.~8.5]{Sch} gives a commutative square
\begin{equation}\label{eq:toricsquare}
\begin{tikzcd}[column sep=huge,row sep=large]
 \lvert T_{\Sigma,K^\flat}^{\ad}\rvert \arrow[r,"{\pi_\Sigma}"]
      \arrow[d,hook,"{j^{\flat,\ad}}"'] &
 \lvert T_{\Sigma,K}^{\ad}\rvert \arrow[d,hook,"{j_K^{\ad}}"]\\
 \lvert (\PP^N_{K^\flat})^{\ad}\rvert \arrow[r,"\pi"'] & \lvert (\PP^N_K)^{\ad}\rvert.
\end{tikzcd}
\end{equation}
Take the neighborhood $U$ given by Theorem~\ref{thm:main} and
Corollary~\ref{cor:persistence} for the composite embedding
$V\hookrightarrow T_{\Sigma,k}\hookrightarrow\PP^N_k$.
Apply Scholze's approximation theorem for set-theoretic complete
intersections \cite[Cor.~8.8]{Sch} in a sufficiently small neighborhood
of $|V_K^{\ad}|$ inside $(j_K^{\ad})^{-1}(U)$.
It gives a closed $d$-dimensional subvariety $Z\subseteq T_{\Sigma,K^\flat}$
with
\[
 |Z^{\ad}|\subseteq\pi_\Sigma^{-1}\big((j_K^{\ad})^{-1}(U)\big).
\]
By \eqref{eq:toricsquare}, $|j^\flat(Z)^{\ad}|\subseteq\pi^{-1}(U)$.
Since $j^\flat$ is a closed immersion, $\dim j^\flat(Z)=d$, contradicting
the choice of $U$.
\end{proof}


\clearpage
\fancyhead[R]{\small\textsc{References}}
\end{document}